\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype,booktabs,tikz}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\author{Obinna Okechukwu}
\date{}

\hypersetup{pdfauthor={Obinna Okechukwu},pdftitle={Full-measure universality and strongly meager sets}}
\title{Full-measure universality and strongly meager sets}
\newcommand{\C}{2^\omega}
\newcommand{\G}{\mathcal G}
\newcommand{\U}{\mathcal U}
\newcommand{\SM}{\mathrm{SM}}
\newcommand{\VM}{\mathrm{VM}}
\newcommand{\VA}{\mathcal F_{\aleph_0}}
\newcommand{\FM}{\mathcal F}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\Prob}{\mathbb P}
\newcommand{\dd}{\,d}
\begin{document}
\maketitle
\begin{abstract}
In the full-measure version of the Erd\H os similarity problem, a set of reals
is universal if every conull set contains an invertible affine copy of it.
Yavicoli proved that every analytic universal set is countable. For arbitrary
sets Jung and Lai conjectured in 2024 that translations always suffice
and asked in 2025 whether
universal sets form a $\sigma$-ideal. We prove that both questions are
independent of ZFC, assuming its consistency. Under the continuum hypothesis
we construct a set that fits into every conull set by dilation alone, although
no countable family of translates of one particular conull set covers it. We
also construct two sets that individually fit into every conull set by
translation but whose union fails to be universal. We prove that in a Cohen
extension every universal set is countable. We answer a further question
of Shelah and Wohofsky (2016) by constructing, under the continuum hypothesis, a subset of the
Cantor group covered by two translates of each conull set, yet admitting no
countable partition whose pieces each fit by translation into every conull
set. The key is to control differences between exceptional translations so
that at least one of two choices always works.
\end{abstract}
\noindent\textbf{Keywords.} Full-measure universality, strongly meager sets,
very meager sets, Cohen forcing.

\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 03E35, Secondary 03E17.

\section{Introduction}

Erd\H os \cite[Problem~4.33.7, p.~204]{Erdos} asked in 1974 whether
every infinite pattern on the line can be avoided up to similarity
by a measurable set of positive measure. Requiring the avoiding set
to have full measure changes even the case of a sequence.
For which sets $X\subset\R$ does every set of full Lebesgue measure
contain some $sX+b$ with $s\ne0$? Jung and Lai
\cite[Conjecture 4.5 and Remark 4.6(3)]{JL} asked whether every such
$X$ can be placed by translation alone and whether these sets form a
$\sigma$-ideal. The first assertion is their conjecture that the freedom
to change scale adds no new sets. The second asks in particular
whether two patterns that fit separately must fit together.

Write $\FM$ for the class of these full-measure universal sets and
$\SM$ for the strongly meager sets, those for which translations
suffice. Equivalently, $X\in\SM$ if $X+M\ne\R$ for every null set $M$.
Indeed, the shifts taking at least one point of $X$ into $-M$ form
$-(X+M)$. Both classes are hereditary and contain all countable sets, since
countably many points exclude only a null set of translations.

In additive terms $X\in\FM$ means that for each null $M$ some
$s\ne0$ satisfies $X+sM\ne\R$ \cite[Proposition~3.2]{JLM}.
The difficulty in passing from translations to affine maps is already
visible for a perfect set $P$. Erd\H os, Kunen and Mauldin
\cite[Theorem~1]{EKM} found, for each nonempty perfect $P\subset\R$,
a null set $M$ with $P+M=\R$. Thus every translate of $P$ meets $-M$.
Applying the theorem separately to each $sP$ gives an obstacle that
may depend on $s$. A countable union handles countably many scales,
but we need one null set for all of them.

Gallagher, Lai and Weber \cite[Theorem~1.5]{GLW} found a single
conull set avoiding affine copies of every Cantor set of positive
Newhouse thickness. Allowing the obstacle to depend on the pattern,
Shmerkin and Yavicoli \cite[Theorem~1.3]{SY} obtained such a common
obstacle for Borel sets of logarithmic Hausdorff dimension greater
than one or logarithmic packing dimension greater than two.
Yavicoli \cite[Theorem~1.1]{Y} proved that every uncountable analytic
subset of the line has a null set meeting every affine copy.
Among analytic sets both classes therefore consist of the countable
sets. We prove that for arbitrary sets neither question has a ZFC answer.
\begin{theorem}\label{main}
Assuming the consistency of ZFC, each of the statements
\[
  \FM=\SM,\qquad \FM\text{ is a }\sigma\text{-ideal}
\]
is independent of ZFC. Under the continuum hypothesis (CH) both fail.
More precisely,
\begin{enumerate}
\item there is an $X\subset(0,1]$ such that each conull set contains
$sX$ for some $1\le s\le2$, yet no countably many translates of one
particular conull set cover $X$,
\item there are $X_0,X_1\in\SM$ with $X_0\cup X_1\notin\FM$.
\end{enumerate}
There exists a Cohen extension in which both classes consist of
the countable sets.
\end{theorem}

Bartoszy\'nski and Shelah \cite[Theorem~1.12]{BS} proved under CH that strongly
meager sets in the Cantor group need not be closed under finite unions. To settle the union
question here we must defeat every slope with the same null set. In
the other direction, Carlson's consistency theorem for the dual Borel
conjecture \cite{Car} (see also \cite[Theorem~1.24]{W}) concerns translations. We give a forcing argument
that allows even countably many affine maps for each target.

\subsection{Choosing a partition before the target}
We work in either $G=\R$ or the Cantor group $G=\C$ with coordinatewise
addition modulo two and fair product measure. Let $\G$ be the group of
invertible affine maps on the line, and the translations in the Cantor
case. We write $T_u(x)=x+u$. For a positive integer $k$ or $k=\aleph_0$
let $X\in\mathcal F_k$ mean that for every Borel null $M$ there is a list
$L\subset\G$ of at most $k$ maps with
\[
 X\subseteq\bigcup_{f\in L} f^{-1}(G\setminus M).
\]
Every null set has a Borel null superset, so restricting the obstacles
to Borel sets costs nothing. Define $\mathcal T_k$ by requiring
translations. Thus $\mathcal F_1=\FM$ and $\mathcal T_1=\SM$.
The very meager sets are $\VM=\mathcal T_{\aleph_0}$, in the terminology
of Kysiak used by Shelah and Wohofsky \cite[Definition 2.1]{SW}.
Write $\sigma(\mathcal I)$ for countable unions of members of
$\mathcal I$ and $\mathcal F_{\rm fin}$ for the class allowing a
finite list whose length may depend on the target.

If $X$ is a countable union of strongly meager sets, a translate
for each piece witnesses $X\in\VM$. Conversely, a countable list
of translations gives a partition by assigning each point to the
first translation that works. This partition depends on $M$.
Shelah and Wohofsky \cite[Question 2.2]{SW} asked whether one can
choose a partition in advance in the Cantor group. Goldstern, Kellner, Shelah and Wohofsky
\cite[p.~247]{GKSW} constructed a model of both the Borel conjecture
and its dual. Shelah and Wohofsky \cite[Theorem~3.1]{SW} showed
that in this model even the very meager sets are countable,
so the two classes agree there. We prove that under CH even two translations can
give a counterexample.

\begin{theorem}\label{hierarchy}
Under CH, in both groups,
\[
 \mathcal T_{k+1}\not\subseteq\sigma(\mathcal F_k)\quad(k\ge1),
 \qquad
 \VM\not\subseteq\sigma(\mathcal F_{\rm fin}).
\]
In particular $\sigma(\SM)\subsetneq\VM$ in the Cantor group.
In one forcing extension, $\VA$ consists of the countable sets
in both groups.
\end{theorem}
For the Cantor group, countability of very meager sets in
Carlson's Cohen model is due to Kysiak, as reported by Wohofsky
\cite[discussion before Theorem~1.21]{W}. Our argument on the
line treats countable lists of affine maps with arbitrary nonzero
slopes in the same extension.

In fact $\mathcal F_{\rm fin}=\bigcup_{k\ge1}\mathcal F_k$.
If no uniform bound works, the union of one null witness against each
bound defeats every finite list. The second separation in
Theorem~\ref{hierarchy} allows different bounds on different pieces.

Why should two translations suffice? Suppose that a map $f$ prevents
us from using either shift $T_u$ or $T_v$. The two exceptional maps
$fT_u^{-1}$ and $fT_v^{-1}$ have quotient $T_{u-v}$. The unknown
map cancels. We can therefore choose the shifts before knowing $f$
if we can keep the set of exceptional differences small.

The two models require different ways of constructing a null set.
Under CH we want to meet every affine copy of a set while we are
still choosing its points. Thus we need a null set flexible enough
to meet a copy even when countably many shifts of the new point
must avoid other null sets. In the Cohen model the points are
already fixed. There we exploit the fact that a small open set
can meet every copy of a finite subset for a compact range of maps.

\section{Meeting and avoiding null sets}\label{sec:grid}
We want $f(x)$ to lie in a prescribed null set and $g(x)$ to
avoid a second null set $M$. In the variable $y=g(x)$, the map
determining the first condition is $fg^{-1}$. Suppose that the
two conditions are compatible unless $fg^{-1}$ belongs to an
exceptional set $P$. If both choices $g=T_u,T_v$ fail, then
\[
 (fT_u^{-1})^{-1}fT_v^{-1}=T_{u-v}\in P^{-1}P.
\]
The unknown $f$ has disappeared. We construct exceptional sets so that
the forbidden differences have measure zero. Small measure of $P$
alone cannot give this conclusion, since even a null Cantor set can
have an interval of differences.
Let $D=[0,1]$ or $\C$ respectively. A subset of a parameter space is called null below if it is contained in a measurable set of measure zero. In particular this convention does not require an image of an arbitrary set to be measurable.

\begin{theorem}\label{sim}
There exist Borel null sets $N_r\subset G$ indexed by $r\in\C$
and relations $B(M)\subset\C\times\G$ indexed by Borel null sets $M$
with the following properties. For any two finite or countable lists
\[
                (r_i,f_i),\qquad (M_j,g_j)
\]
with $f_i,g_j\in\G$ and $M_j$ Borel null, we have
\begin{equation}
 \begin{gathered}
 (r_i,f_i g_j^{-1})\notin B(M_j)\quad\text{for all }i,j\\
 \Longrightarrow\quad
 \exists x\in D\quad f_i(x)\in N_{r_i}\ \text{for all }i,\quad
                   g_j(x)\notin M_j\ \text{for all }j .
 \end{gathered}\label{eq1}
\end{equation}
Products mean composition, with the rightmost map applied first. The exceptional relations have the following four properties. Put $P_M=\{k:(r,k)\in B(M)\text{ for some }r\}$.
\begin{enumerate}\setlength{\itemsep}{3pt}
\item The projection of $B(M)$ onto the label space $\C$ is null.
\item For every fixed $f\in\G$, the set of $u\in G$ with $fT_u^{-1}\in P_M$ is null.
\item For any $M,M'$, the set of $v$ with $T_v\in P_M^{-1}P_{M'}$ is null.
\item On the line the slopes of $P_M$ form a null set. Given in advance any atomless Borel probability $\rho$ on the nonzero reals, we can also make this set $\rho$-null for every $M$.
\end{enumerate}

\end{theorem}

We prove Theorem~\ref{sim} in three steps. A random grid will
preserve the mass of earlier intersections. Almost orthogonality
will bound how many maps can concentrate this mass near a null set.
We then synchronize the exceptional levels to control quotients
and use compactness to meet all countably many conditions.

We take a separate sparse grid for each finite prefix of a label.
Pulling two grids back by sufficiently different affine maps makes their
centered indicators almost orthogonal. Consequently only a bounded
number of well-separated maps can correlate with a given obstacle.
To control differences we need the two maps to be exceptional at
the same levels. We use one free ultrafilter to select these levels
for every obstacle.
\subsection{Keeping mass on the previous intersections}
A finite analogue in the Cantor group helps explain the normalization.
Bartoszy\'nski, Nowik and Weiss \cite[Theorem~4(1)]{BNW} construct
a set in a finite binary group for which the intersection of any
$k$ translates by distinct elements has relative size close to $2^{-k}$,
for fixed $k$ and sufficiently many coordinates. Multiplying
the indicators by two at each step nearly preserves total mass.
Here the densities must tend to zero, and two maps of the line
can nearly agree on some grid cells. We will isolate the coincidences
that prevent the corresponding estimate.

Each time we impose another condition $f(x)\in K$ we multiply
the current density by $\one_K(f(x))/p$, where $p$ is the
probability of retaining a grid cell. We want the total mass to
change very little. We also want to prevent mass from accumulating
near the null sets we have promised to avoid. For $n\ge1$ put
\[
 p_n=2^{-n},\qquad \eps_n=2^{-n-6},\qquad
 D_n=\prod_{j\le n}p_j^{-1},\qquad D_0=1.
\]
Each grid has expected relative density $p_n$. The normalization
costs at most $D_n$ after $n$ levels. We reserve $\eps_n$ for
the error of each comparison so that even $2n$ comparisons per
level cost only $2\sum_n n\eps_n=1/16$ in total.
At level $n$ there will be closed sets $K_{n,w}$ indexed by binary words of length $m_n$. They will be finite unions of intervals, or cylinders in the Cantor case. We will have $|K_{n,w}|\le 100 n^4p_n$ and use
\begin{equation}
 N_r=\bigcap_{a\ge1}\bigcup_{n\ge a} K_{n,r|m_n},\qquad
 \Delta_{n,w}=p_n^{-1}\one_{K_{n,w}}-1.\label{eq2}
\end{equation}
Here $r|m$ is the length $m$ prefix. The series of length bounds converges, so each $N_r$ is null.

On the line let $W_n$ be the compact set $1/n\le|s|\le n$, $|b|\le n$ and use the maximum distance on the pair $(s,b)$. Set $Y_n=[-2n,2n]$ and $V_n=W_{4n^3}$. Then $g(D)\subset Y_n$ and $fg^{-1}\in V_n$ whenever $f,g\in W_n$. For $\C$ use all translations for both windows and $Y_n=\C$. A ball of level $\ell$ means agreement on the first $\ell$ translation bits, and has measure $2^{-\ell}$.

The possible densities on $D$ just before level $n$ are the products
\[
 R(x)=\prod_{j\in J}p_j^{-1}\one_{K_{j,w_j}}(f_j(x)),
 \qquad J\subseteq\{1,\ldots,n-1\},\qquad f_j\in W_j.
\]
The empty product is one. To estimate how much mass lies near
an obstacle for a map $g\in W_n$, we transport $R\,dx$ by $g$. Its density $Z=Z_{R,g}$ on $Y_n$ is
\begin{equation}
 Z(y)=|s_g|^{-1}\one_{g(D)}(y)R(g^{-1}y),\qquad
                  \|Z\|_2\le A_n=\sqrt n D_{n-1},\label{eq3}
\end{equation}
with the factor one for translations. Extend $R$ by zero off $D$.

This family is compact in $L^1$. In the real case, for fixed discrete choices, convergence of parameters gives pointwise convergence except at finitely many limiting endpoints. The uniform bound $nD_{n-1}$ gives convergence in norm. In the Cantor case there are only finitely many different functions. Choose a finite net $\mathcal Z_n$ from the family with $L^1$ error at most $\eps_n p_n/4$.

Write $p=p_n$, $\eps=\eps_n$, $A=A_n$, $Y=Y_n$. The size of this net determines how many balls we need to cover the exceptional pairs. We set
\[
 \tau=\frac{\eps^2}{16 A^2},\qquad
 L_n=n\,|\mathcal Z_n|\left\lceil\frac{8 A^2|Y|}{p^2\eps^2}\right\rceil .
\]
We need summable bounds for the exceptional prefixes and for
pairs of exceptional maps. We therefore choose increasing integers
$m_n,\ell_n$ with $h_n=2^{-\ell_n}$ so that
\begin{equation}
       L_n 2^{-m_n}\le2^{-n},\qquad L_n^2 h_n\le 2^{-n}.\label{eq4}
\end{equation}
On the line also impose $L_n\sup_z\rho([z-h_n,z+h_n])\le2^{-n}$ if a probability was specified. For an atomless probability the supremum tends to zero. Otherwise intervals with uniformly positive mass have bounded centers along a subsequence by tightness, and a limiting center is an atom.

For $k\in V_n$ put $\phi_{w,k}(y)=\Delta_{n,w}(k(y))$ on $Y$. A pair of indices $(w,k),(w',k')$ is separated if the words differ or the map distance exceeds $h_n$. In the Cantor case the second alternative means different prefixes of length $\ell_n$.

\begin{lemma}\label{grid}
We can choose the new sets with the stated size bound and
\begin{equation}
 \begin{aligned}
 |\langle Z,\phi_{w,k}\rangle|&\le\eps/2
        &&(Z\in\mathcal Z_n,\ \text{all }w,k),\\
 |\langle\phi_{w,k},\phi_{w',k'}\rangle|&\le\tau
        &&(\text{separated pairs}).
 \end{aligned}\label{eq5}
\end{equation}
\end{lemma}
\begin{proof} On the line partition $[-20n^4,20n^4]$ into intervals of dyadic length $\delta$, taking closed cells. This contains every $k(Y)$. On $\C$ use depth $d$ cylinders, $\delta=2^{-d}$, with $d>\ell_n$. For each word independently select each cell with probability $p$, and take its union with the other selected cells for that word. The endpoints on the line have measure zero even after each allowed change of variable.

The first integral in \eqref{eq5} has mean zero. The same is true of the second for different words. For the same word the mean integrand vanishes unless $k(y),k'(y)$ belong to the same cell. For different Cantor prefixes this never happens. On the line, even for separation $>h_n/2$, the exceptional length is $O_n(\delta/h_n)$.

Indeed, if $|(s-s')y+b-b'|\le\delta$ somewhere in $Y$, the coefficient gap $|s-s'|$ must be at least $h_n/(4(1+2n))$ for $\delta<h_n/4$, or neither coordinate gap could exceed $h_n/2$. The length bound follows by solving the linear inequality. Since $|\phi|\le p^{-1}$, the mean of the second integral tends uniformly to zero for the pairs just considered. Each expected set size is at most $40n^4p$.

We next estimate the fluctuations around these means. Changing one decision changes each of the integrals or lengths by at most $C_n\delta$. Indeed one cell has preimage of length at most $4n^3\delta$ under a tested map, at most two such preimages are involved and all functions are bounded at this fixed level. There are at most $C'_n/\delta$ decisions, with $m_n$ already fixed.

By McDiarmid's bounded differences inequality \cite[Lemma 1.2]{McD},
if changing decision $i$ changes a real quantity $F$ by at most
$c_i$, then
\[
 \Prob(|F-\E F|\ge a)\le2\exp\big(-2a^2/\textstyle\sum_i c_i^2\big).
\]
Here $\sum_i c_i^2\le C_n^2 C'_n\delta$.
For each fixed positive tolerance the tail probability is therefore at most $2e^{-c_n/\delta}$ here.

This exponential estimate lets us pass to all maps. Only $1/\delta$ distinguishable translations act on the Cantor grid. On the line take a $\delta^2$-net of $V_n$ inside the window, of cardinality $O_n(\delta^{-4})$. At the net points require the first inequality with bound $\eps/4$, the second with bound $\tau/2$ for distinct words or separation $>h_n/2$, and the length bounds. The means above and a union bound over polynomially many tests give an outcome for sufficiently small $\delta$.

Moving a net map by at most $\delta^2$ changes its value by at most $(2n+1)\delta^2$ on $Y$. The preimage of this neighborhood of all grid boundaries has length $O_n(\delta)$, uniformly over the selection of cells. Thus all integral errors tend uniformly to zero. Pairs separated by $>h_n$ retain separation $>h_n/2$ at their net points. This proves \eqref{eq5}. \end{proof}

\subsection{Counting the exceptional maps}
For a Borel null set $M$, fix open covers $O_{M,a}\supset M$ with
\[
                           |O_{M,a}|<\eps_a/D_{a-1}.
\]
At level $n$ declare $(w,k)$ with $k\in V_n$ bad for $M$ if for some $a\le n$ and $Z\in\mathcal Z_n$,
\[
                    |\langle Z\one_{O_{M,a}},\phi_{w,k}\rangle|>\eps_n/2 .
\]
Call this set $B_n(M)$. All grids are already fixed. In particular $M$ may have been defined using the entire construction.

\begin{lemma}\label{balls}
The bad pairs can be covered by at most $L_n$ sets each specifying one word and a closed map ball of radius $h_n$ (one prefix in the Cantor case).
\end{lemma}
\begin{proof} Fix $a,Z$. For $q$ pairwise separated bad pairs for this test, choose signs $\sigma_i$ making the respective integrals positive. Cauchy--Schwarz and \eqref{eq5} give
\[
 \left(\frac{q\eps_n}{2}\right)^2
   \le A_n^2\left\|\sum_{i=1}^q\sigma_i\phi_i\right\|_2^2
   \le A_n^2\big(q|Y_n|p_n^{-2}+q^2\tau\big).
\]
Absorb the last term to get $q\le8A_n^2|Y_n|p_n^{-2}/\eps_n^2$. Greedily add separated points until none can be added. Their balls cover. Sum over $a,Z$. \end{proof}

We now return to the original coordinates. For every earlier density $R$ and $f\in W_n$, \eqref{eq5} applied with $g$ the identity, together with the net error, gives
\begin{equation}
                   \left|\int_D R(x)\Delta_{n,w}(f(x))\dd x\right|\le\eps_n.\label{eq6}
\end{equation}
For $g\in W_n$ and $(w,fg^{-1})\notin B_n(M)$, for every $a\le n$,
\begin{equation}
 \left|\int_D R(x)\one_{O_{M,a}}(g(x))\Delta_{n,w}(f(x))\dd x\right|\le\eps_n.\label{eq7}
\end{equation}
Indeed, in the variable $y=g(x)$ the new factor is
$\phi_{w,fg^{-1}}(y)$ and the old density is $Z_{R,g}$.
Replacing the latter by its net representative costs at most
$\eps_n/4$ even on $O_{M,a}$. This explains why the exceptional
set need only exclude relative maps.

\subsection{Synchronizing the levels}
By the ultrafilter theorem \cite[Theorem 7.5]{Jech}, the cofinite
filter on the positive integers extends to an ultrafilter $\U$.
Every member is infinite since its complement cannot be cofinite.
Call members of $\U$ large. Define
\begin{equation}
 (r,k)\in B(M)\quad\Longleftrightarrow\quad
        \{n:(r|m_n,k)\in B_n(M)\}\text{ is large}.\label{eq8}
\end{equation}
Every fixed map is in $V_n$ eventually. Membership in $B(M)$ implies infinitely many finite-level exceptions. Nonmembership gives a large set of good levels.

For the label projection, the exceptional prefixes at level $n$ have total measure at most $L_n2^{-m_n}$. For slopes the exceptional intervals have total length at most $2L_nh_n$, and the optional $\rho$-mass bound also sums. A limsup of sets of summable measures is null, by taking the union of any tail.

For fixed $f(x)=sx+b$, the intercept of $fT_u^{-1}$ is $b-su$, so the exclusions for $u$ cost at most $2L_nh_n/|s|$ at level $n$. In the Cantor group they cost at most $L_nh_n$. This proves claims 1, 2 and 4.

For claim 3 take $k\in P_M$, $k'\in P_{M'}$ and $k^{-1}k'=T_v$. Both exceptions occur at the \emph{same} infinitely many levels, by finite intersection in $\U$. In the Cantor group the possible differences at each such level are covered by $L_n^2$ prefixes of length $\ell_n$.

On the line fix a window $W_m$ containing both maps. The translation component of $k^{-1}k'$ is $(b'-b)/s$. On $W_m\times W_m$ this expression varies by at most $C_m h_n$ within any pair of level $n$ balls, by subtraction and $|s|\ge1/m$. The projected possibilities lie in at most $L_n^2$ intervals of this length. By \eqref{eq4} their limsup is null. Take the countable union over $m$.

Two infinite sets of levels can be disjoint. Taking a separate limsup
for each map in place of \eqref{eq8} would lose precisely the
simultaneous estimate for differences.

\begin{proof}[Completion of the proof of Theorem~\ref{sim}]
We prove \eqref{eq1}. If there are no pairs $(r_i,f_i)$, the countably many
pullbacks of the null sets cannot cover $D$. Otherwise we repeat
each pair infinitely often, since membership in $N_{r_i}$ requires
infinitely many visits. We enumerate the pairs $(M_j,g_j)$,
repeating them if the list is finite and nonempty. For an empty
list all estimates involving these pairs are vacuous.

At step $l$ let $(r,f)$ be the current pair. We choose $n=n_l$ strictly larger than earlier levels, with $f$ and the first $l$ forbidden maps in $W_n$, such that
\[
                  (r|m_n,fg_j^{-1})\notin B_n(M_j)\qquad (j\le l).
\]
This is possible by \eqref{eq1}'s hypothesis and \eqref{eq8}, intersecting finitely many large sets. Starting with $R_0=1$ on $D$, put
\[
 R_l(x)=R_{l-1}(x)\,p_n^{-1}\one_{K_{n,r|m_n}}(f(x)),
 \qquad U_l=g_l^{-1}(O_{M_l,n})
\]
when the $l$th forbidden test is present. The density $R_{l-1}$ is of the form used at level $n$. Formula \eqref{eq6} gives
\[
                         \int_D R_l\ge1-\sum_{n\ge1}\eps_n .
\]

The previous mass of $U_l$ is bounded by $D_{n-1}n|O_{M_l,n}|\le n\eps_n$. By \eqref{eq7} the multiplication changes the mass of each of $U_1,\ldots,U_l$ by at most $\eps_n$. Their cover indices $n_j$ are all at most $n$. Summing the initial charges and all later increments, at every step $L$ we obtain
\[
            \sum_{j\le L}\int_{D\cap U_j}R_L
            \le\sum_{l\le L}(n_l+l)\eps_{n_l}
            \le 2\sum_{n\ge1}n\eps_n=\frac1{16}.
\]
Thus there is a point satisfying the first $L$ closed grid requirements and outside the first $L$ open forbidden sets. These finite solution sets are nested, nonempty and compact in $D$. A common point visits each prescribed family of grids infinitely often and avoids every forbidden set.  \end{proof}
\section{Separations under the continuum hypothesis}\label{ch}
Under CH the real numbers have cardinality $\aleph_1$. Write $\omega_1$ for the first uncountable ordinal. Enumerate a cofinal list of Borel null sets $M_\alpha$ for $\alpha<\omega_1$. Null $G_\delta$ sets suffice and have real codes, by a countable base. A countable sequence of reals also has a real code, by interleaving digits. In all the recursions below, the predecessors of any one stage are countable.

\subsection{A dilation that no list of translations can replace}

On the line include zero in every $M_\alpha$. Fix one label $r$ of Theorem~\ref{sim}, and enumerate all countable sequences of translations as $(f_{\alpha,i})_{i\ge1}$ for $\alpha<\omega_1$.

Suppose $x_\beta\in(0,1]$ for $\beta<\alpha$ have been chosen. Choose $s_\alpha\in[1,2]$ so that
\[
  s_\alpha x_\beta\notin M_\alpha\quad(\beta<\alpha),\qquad
  1/s_\alpha\notin\{\text{slopes of }P_{M_\alpha}\}.
\]
Each earlier nonzero point excludes a null set of choices. The last exclusion is null by property 4, since inversion is Lipschitz on $[1/2,1]$. Put $g_\alpha(x)=s_\alpha x$.

For every $\beta\le\alpha$ and every $i$, the relative map $f_{\alpha,i}g_\beta^{-1}$ has slope $1/s_\beta$, hence is outside $P_{M_\beta}$. Apply \eqref{eq1} to obtain $x_\alpha\in D$ such that
\[
 f_{\alpha,i}(x_\alpha)\in N_r\quad(i\ge1),\qquad
        g_\beta(x_\alpha)\notin M_\beta\quad(\beta\le\alpha).
\]
It is nonzero because $0\in M_\alpha$. Let $X=\{x_\alpha:\alpha<\omega_1\}$. Each $g_\beta$ takes the whole of $X$ off $M_\beta$, by the choices before and after stage $\beta$. Every countable list of translations fails at one $x_\alpha$ for the same $N_r$. Thus $X\in\FM\setminus\VM$.

\subsection{A union of two strongly meager sets}
We give the second example in Theorem~\ref{main}. The argument also works with just the translation group of $\C$. Fix a label $r$, enumerate all maps in $\G$ as $f_\alpha$ and again use cofinal $M_\alpha$. We build two sets $X_0,X_1$ by adding one point of one color at each stage.

The choice of color must remain free until we know which of
the two families of shifts is compatible with $f_\alpha$. At stage
$\alpha$ we choose $g_{\alpha,c}=T_{u_{\alpha,c}}$ successively
for $c=0,1$ so that each takes all earlier points of its color off
$M_\alpha$. For shifts of different colors we maintain
\begin{equation}
 g_{\beta,c} g_{\gamma,1-c}^{-1}
       \notin P_{M_\beta}^{-1}P_{M_\gamma}.\label{eq9}
\end{equation}
It suffices to check each unordered pair once, since reversal takes inverses. When choosing the next shift, \eqref{eq9} excludes a translate or reflection of a null set by property 3. The earlier points exclude countably many more null sets. Hence the choices exist.

For $f=f_\alpha$ call a color $c$ unavailable if some $\beta\le\alpha$ has $fg_{\beta,c}^{-1}\in P_{M_\beta}$. If both colors were unavailable, for some $\beta,\gamma\le\alpha$ we would have
\[
  (fg_{\beta,0}^{-1})^{-1}(fg_{\gamma,1}^{-1})
               =g_{\beta,0}g_{\gamma,1}^{-1}
               \in P_{M_\beta}^{-1}P_{M_\gamma},
\]
contradicting \eqref{eq9}. For an available color $c$, \eqref{eq1} now supplies $x_\alpha\in D$ with
\[
         f_\alpha(x_\alpha)\in N_r,\qquad
         g_{\beta,c}(x_\alpha)\notin M_\beta\quad(\beta\le\alpha).
\]
Add it to $X_c$. The sets may overlap, which has no effect on the argument.

For every $\beta,c$, earlier and later points alike satisfy $g_{\beta,c}(X_c)\cap M_\beta=\varnothing$. Thus $X_c\in\SM$. Every $f\in\G$ sends some point of $X_0\cup X_1$ into $N_r$. This proves $X_0\cup X_1\notin\FM$.

\subsection{Two translations for each obstacle}
We now use the labels. We want one set $X$ on which two translations work for each particular $M_\alpha$, but for which no fixed division into countably many $\FM$ sets works. Use either group. Fix a bijection $d:\G\to\omega_1$.

The labels let us defeat a proposed decomposition one piece at
a time. For each $\gamma<\omega_1$ choose a different $r_\gamma\in\C$ outside the label projections of all $B(M_\alpha)$ for $\alpha<\gamma$. This is possible by property 1. Thus
\begin{equation}
 \gamma>\alpha\quad\Longrightarrow\quad
           (r_\gamma,k)\notin B(M_\alpha)\quad\text{for every }k.\label{eq10}
\end{equation}

To describe all possible choices of maps for a putative partition,
we consider infinite sequences $(\gamma_i,f_i)_{i\ge1}$ with
\begin{equation}
                       \gamma_{i+1}>\max(\gamma_i,d(f_i)).\label{eq11}
\end{equation}
There are at most continuum many such sequences, so we enumerate
them in $\omega_1$ stages. For each sequence we seek a single point
$x\in X$ with $f_i(x)\in N_{r_{\gamma_i}}$ for every $i$.

At stage $\alpha$ choose translations $g_{\alpha,0},g_{\alpha,1}$ both taking all earlier points off $M_\alpha$. Also require
\begin{equation}
 \begin{aligned}
    fg_{\alpha,c}^{-1}&\notin P_{M_\alpha}
           &&(d(f)\le\alpha,\ c=0,1),\\
    g_{\alpha,0}g_{\alpha,1}^{-1}&\notin P_{M_\alpha}^{-1}P_{M_\alpha}.
 \end{aligned}\label{eq12}
\end{equation}
The first line excludes countably many null sets of shifts by property 2. After the first shift is fixed, the last line excludes one more by property 3. No comparisons with other obstacles are needed here.

For a fixed $\beta$, the label condition protects all indices with
$\gamma_i>\beta$ and the first line of \eqref{eq12} protects every
map with $d(f_i)\le\beta$. The intervals $[\gamma_i,d(f_i))$ are
disjoint by \eqref{eq11}. At most one index remains.
For the sequence at stage $\alpha$, consider each $\beta\le\alpha$ separately. We must choose one $c(\beta)\in\{0,1\}$ such that
\begin{equation}
     (r_{\gamma_i},f_i g_{\beta,c(\beta)}^{-1})\notin B(M_\beta)
                                  \quad\text{for every }i.\label{eq13}
\end{equation}
For all but at most one $i$, \emph{both} choices work by disjointness of the ordinal intervals. For the possible remaining index, failure of both choices would put $g_{\beta,0}g_{\beta,1}^{-1}$ in $P_{M_\beta}^{-1}P_{M_\beta}$ by the quotient identity above. This contradicts \eqref{eq12}.

With these shifts, \eqref{eq1} gives $x_\alpha\in D$ with
\[
 f_i(x_\alpha)\in N_{r_{\gamma_i}}\quad(i\ge1),\qquad
 g_{\beta,c(\beta)}(x_\alpha)\notin M_\beta\quad(\beta\le\alpha).
\]
The choices $c(\beta)$ may depend on this new point. Put $X=\{x_\alpha:\alpha<\omega_1\}$. For each $\beta$, both translations work for the earlier points and at least one works for each later point, including $x_\beta$. Consequently
\[
             X\subseteq g_{\beta,0}^{-1}(G\setminus M_\beta)
                        \cup g_{\beta,1}^{-1}(G\setminus M_\beta).
\]

Why does this rule exclude every fixed partition? If $X=\bigcup_{i\ge1}X_i$ with every $X_i\in\FM$, start with $\gamma_1=0$. Given $\gamma_i$, choose $f_i$ with $f_i(X_i)\cap N_{r_{\gamma_i}}=\varnothing$. Next take $\gamma_{i+1}$ larger than both $\gamma_i$ and $d(f_i)$. This sequence satisfies \eqref{eq11}. Its point $x_\alpha$ belongs to no $X_i$, a contradiction. This proves the two-translation case of Theorem~\ref{hierarchy}.

\subsection{Finite lists of placements}
The same argument works for $h=k+1$ shifts, or for
$h=\aleph_0$. We impose the first line of \eqref{eq12} for every
shift and the second for every pair of distinct shifts. Choosing
the shifts successively still excludes only countably many null
sets at each choice.

Now the $i$th pair consists of a label index $\gamma_i$ and a
nonempty finite list $L_i$ of fewer than $h$ maps. The spacing
condition becomes
\[
             \gamma_{i+1}>\max\big(\{\gamma_i\}\cup\{d(f): f\in L_i\}\big).
\]
Again there are at most continuum many sequences. For an obstacle at $\beta$ there is at most one row $i$ with $\gamma_i\le\beta<\max_{f\in L_i}d(f)$. All other rows are good for every shift by \eqref{eq10} or \eqref{eq12}. Within that one row each map rules out at most one shift by the quotient calculation. Fewer than $h$ shifts are lost. Select a remaining shift for that obstacle. Formula \eqref{eq1} gives a point sent into $N_{r_{\gamma_i}}$ by every map of every row, and missing each obstacle under its selected shift.

If the resulting set were a countable union of pieces admitting fewer than $h$ placements per target, choose for piece $i$ such a list $L_i$ taking each point outside $N_{r_{\gamma_i}}$ by at least one member. Then choose the next ordinal as above. The resulting sequence contradicts the cover, as in the two-translation case.
\section{Countability in a Cohen extension}

The two arguments for countability have different inputs. Geometry
gives a small open set that meets many images of a finite pattern.
Forcing lets us choose such sets after seeing an uncountable family
of points, even though we must deal with maps that may depend on the
chosen open sets.

\subsection{A finite witness for a compact family}
For countability we first cover a compact range of affine maps
using a finite subset of the given pattern. At one Cohen coordinate
we can force such a cover to occur arbitrarily late. We will add
this coordinate last, after the points of the pattern have been fixed.

For the real line the following lemma also follows from
Yavicoli \cite[Theorem 1.1]{Y}. The closure of an uncountable set
contains a perfect set, so a null set meeting all affine images of that
perfect set can be enlarged to an open set of arbitrarily small measure.
Openness gives a hit on the original set, and compactness of the
parameter family gives finitely many witnesses. Our direct proof uses just one frequency outside a small
family of slope intervals. On those intervals we adapt the binary
splitting argument of Yavicoli \cite[Lemmas~3.1--3.2]{Y}.
\begin{lemma}\label{finite}
For either group, let $A$ be uncountable and $Q\subset\G$ compact. For every $\delta>0$ there exist finite $F\subset A$ and an open $U$ with $|U|<\delta$ such that
\begin{equation}
                   f(F)\cap U\ne\varnothing\qquad(f\in Q).\label{eq14}
\end{equation}
We may take finite unions of bounded rational open intervals on the line and finite unions of cylinders on the Cantor group.

\end{lemma}
\begin{proof} In the Cantor group we use Lorentz's covering
theorem in the form of Bartoszy\'nski and Shelah
\cite[Theorem~2.1]{Cover}. For some $k$ there is a set $C\subseteq 2^k$
with $|C|<\delta 2^k$ and $(A\restriction k)+C=2^k$.
Take one point of $A$ for each prefix in $A\restriction k$ to form $F$,
and let $U$ be the union of the cylinders with prefixes in $C$.
Every translation has prefix $a+c$ with $a\in A\restriction k$ and
$c\in C$, so it sends our representative of $a$ into $U$.

On the line a single frequency will handle most slopes. For
the remaining slopes we need a bound proportional to the width
of a narrow band. We first prove that bound.

We restrict $A$ to a bounded uncountable subset and remove the
points lying in rational intervals meeting this subset countably.
This removes only countably many points, so every neighborhood
of a remaining point still meets the remaining set uncountably. Write $I$ for a bounded open interval containing $x+tA$ for $0\le x\le1$, $1\le t\le2$, using this bounded part.

For $0<r<1/16$ we build a binary tree of height $l$ in $A$.
At each split we surround two distinct points by open intervals
of diameter less than $r/4$ times their gap. Each interval still
contains uncountably many points, so the construction continues
to depth $l$, where we retain one point per interval. At each split,
if $d$ is the distance between any two representatives from opposite
children, each child cluster has diameter at most $rd$.

For a fixed $u\in[1,2]$ consider $|t/u-1|\le r$ inside the box. At each split give $y\in I$ the test
\[
              y/(2ud)+\theta\pmod 1\ \in J,\qquad |J|=p=1/2+4r,
\]
where $J$ is an open arc on the unit circle and the split has its own phase $\theta$. The two image representatives have circular distance at least $1/2-r/2$. The phase variation within a child is at most $(1+r)r/2$. Trimming that much at both ends leaves an arc of length $>1/2+r/2$. Its complement cannot contain both representatives. Thus one \emph{whole child} passes at every split.

The set of $y\in I$ passing every test along some path is open.
For each allowed copy we descend through children that pass their
parent's test, so the final leaf belongs to this open set. With
independent uniform phases the probability $q_j$ that a fixed
$y\in I$ passes along some path of length $j$ satisfies
\[
 q_0=1,\qquad q_{j+1}=p(2q_j-q_j^2).
\]
The common parent test costs $p$, then one of two independent subtrees must pass. The sequence decreases to $(2p-1)/p\le16r$, since the recursion is increasing and preserves the interval from that fixed point to one. For $l$ large some choice of phases therefore costs at most $17r|I|$, by integration.

To avoid paying this cost for every band, we use the same periodic
open set for most of them.
Let $0<h<1/8$ and $\beta>0$. Pick $m$ distinct points $a_j$ in the bounded part of $A$ with minimum separation $\sigma>0$. Take $\xi$ uniform in $[L,2L]$. For each fixed $u\in[1,2]$, except with probability at most $\beta$, we can arrange
\begin{equation}
          \min_{j\le m}\|\xi u a_j+v\|_{\R/\mathbb Z}<h
                             \quad\text{for every }v\in\R/\mathbb Z,\label{eq15}
\end{equation}
by choosing $m$ large before $L$. Here the norm denotes distance to zero on the circle.

Indeed take $v$ independently uniform and let $Z$ count the phases in the open centered arc of length $h$. Its mean is $mh$. Each off-diagonal joint probability is at most $h^2+1/(L\sigma)$, since averaging over $v$ gives the overlap of that arc and its translate through $\xi u(a_j-a_k)$. This periodic overlap has mean $h^2$, is bounded by one and is averaged over length at least $L\sigma$. Thus
\[
              \Prob(Z=0)\le\frac{\operatorname{Var}Z}{(mh)^2}
                           \le\frac1{mh}+\frac1{L\sigma h^2}.
\]
Failure of \eqref{eq15} forces $Z=0$ for an arc of $v$ of length at least $h$. Divide the last bound by $h$.

We first fix small $h,\beta$, then $m,L$ as above. We can
now make $r$ so small that $2Lr\max_j|a_j|<h$. We cover $[1,2]$ by at most $2/r$ bands of radius $r$ centered in $[1,2]$. Some $\xi$ has at most $2\beta/r$ bad centers. Good bands are hit by $\{y\in I:\|\xi y\|<2h\}$ by \eqref{eq15}, with cost at most $4h|I|+2/L$. Bad bands cost at most $34\beta|I|$ together by the tree argument. The sum can be made arbitrarily small.

Postcomposing the box $0\le x\le1$, $1\le t\le2$ with real affine maps gives boxes whose interiors cover $\G$, including negative slopes. For a subcover of $Q$ by $b$ boxes we allocate
$\delta/(b|s_i|)$ before postcomposition by the map of slope
$s_i$ for box $i$. Each image then costs less than $\delta/b$. Around each hit take a rational interval inside the open hitting set. That point still hits in a neighborhood of parameters. Compactness leaves finitely many intervals and labels, as required.
\end{proof}
\subsection{One Cohen coordinate}
Bartoszy\'nski and Shelah \cite[proof of Theorem~2.3]{Cover}
use a fresh Cohen coordinate against a single translation.
For countably many maps we first thin the points according to the index
of a successful map, as in the partition argument of Shelah and
Wohofsky \cite[proof of Lemma~3.3]{SW}.
We use the forcing theorem and the product lemma in their usual
forms \cite[Theorem 14.6 and Lemma 15.9]{Jech}. At level $n\ge1$ let $\mathcal A_n$
be the countable discrete set of pairs of open-set codes, one for each
group, as in Lemma~\ref{finite}. Require each component to have measure
less than $2^{-n}$ and allow the empty set. A condition in $\mathbb Q$
specifies finitely many entries of $\prod_n\mathcal A_n$, ordered by
extension. This is countable atomless forcing, hence Cohen forcing.

\begin{lemma}\label{onecohen}
Let $A$ be an uncountable ground-model subset of either group.
Write $U_n$ for the corresponding component of the $n$th generic code.
Then $\mathbb Q$ forces that for every countable family of maps in
$\G$ some $x\in A$ is sent into $M=\limsup_n U_n$ by all of them.
\end{lemma}
\begin{proof}
Suppose a condition forces that a sequence of maps $(f_j)$ witnesses
the contrary. For each $x\in A$ choose a stronger condition $p_x$
and positive integers $j,m,k$ such that $p_x$ forces
\[
 f_j\in W_m,\qquad f_j(x)\notin U_n\quad(n\ge k).
\]
Here $W_m$ is the compact parameter set of Section~\ref{sec:grid}.
Since the forcing is countable, one condition $p$ and one triple
$j,m,k$ work on an uncountable ground-model set $A'\subset A$.
Choose $n\ge k$ unspecified by $p$.

Apply Lemma~\ref{finite} to $A'$ and $W_m$ with budget $2^{-n}$,
obtaining $F$ and $U$. The assertion that $U$ hits all these images
of $F$ holds for new parameters too. On the line, the continuous function
\[
 f\longmapsto\max_{x\in F}\operatorname{dist}(f(x),\R\setminus U)
\]
has a positive rational lower bound on the compact parameter set.
The same bound holds on its countable dense set of rational parameters
in the extension and hence on the entire window. In the Cantor group
only finitely many bits enter the test.
Extend $p$ by assigning $U$ to the selected component of entry $n$
and the empty set to the other. This forces both that $f_j(F)$ meets
$U_n$ and that it misses $U_n$.
\end{proof}
\begin{proof}[Completion of the proofs of Theorems~\ref{main}
and~\ref{hierarchy}]
We work with the finite-support product of $\omega_2$ copies of $\mathbb Q$.
It has the countable chain condition. In an uncountable family of
finite supports, the $\Delta$-system lemma gives an uncountable
subfamily with the same pairwise intersection. Since the intersection
is finite and each factor countable, two conditions agree there and
are compatible. In particular $\omega_1$ is preserved. Indeed each
entry of a name for a countable sequence of countable ordinals has
only countably many possible values, by a maximal deciding antichain.

If a condition forces an uncountable member of $\VA$, take names
for $\omega_1$ distinct points in it below this condition.
Each point name can be chosen with countable support by using
a countable deciding antichain for each binary digit or rational cut
test. There is a coordinate outside the supports of all these names
and of the condition. Factor the product to add that coordinate last.
In the intermediate extension the named points already form an
uncountable set. Their distinctness can be read from their cuts or bits.

Lemma~\ref{onecohen} applies in this intermediate model.
The maps in the lemma may depend on the last coordinate.
The resulting
$M$ is null by summability, yet no countable list of maps works for
these points against $M$. This contradicts membership in $\VA$.
In the other direction countably many points exclude only a null
set of shifts for each obstacle. Thus in this extension all the
classes in question consist precisely of the countable sets.
The relative consistency of CH and the constructions of Section~\ref{ch}
give the opposite conclusions.
\end{proof}

\end{document}